\documentclass[11pt,a4paper]{article}
\usepackage[hmargin=26mm,vmargin=25mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,fancyhdr,microtype}
\definecolor{sea}{HTML}{00685F}
\usepackage[colorlinks,allcolors=sea,pdfauthor={Zhongpai Gao},pdftitle={A Bias in the Largest Prime Factors of Two Quartic Norms}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{cor}[lemma]{Corollary}

\newcommand{\OO}{\mathcal O}

\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\pp}{\mathfrak p}
\newcommand{\qq}{\mathfrak q}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\eps}{\varepsilon}
\newcommand{\Nm}{\mathrm N}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\artanh}{\operatorname{arctanh}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\bk}{\mathcal K}
\newcommand{\bR}{\mathcal R}
\newcommand{\bJ}{\mathcal J}
\newcommand{\Ck}{\mathcal C}
\newcommand{\Eli}{\mathbf K}
\title{\bfseries A Bias in the Largest Prime Factors\\of Two Quartic Norms}
\author{Zhongpai Gao}
\date{}
\begin{document}
\maketitle
\begin{abstract}
How much can we learn about two large integers by keeping just
one prime factor of each? We study two quartic norms in a fixed
real quadratic field. They come from adding or subtracting the
same two random inputs with fixed complex coefficients. For each
norm we record the logarithm of its largest prime factor if that
prime exceeds $M^{25/4}$, and zero otherwise. The inputs are
independent and concentrated near $M^2$. The mean difference
between the two records recovers, up to a vanishing error, the
logarithm of the ratio of the norms at the centers of the samples.

The comparison holds after summing with arbitrary real weights.
Once the diagonal is removed, we give the leading constants for
the number of positive eigenvalues. The count grows like
$(\log M)^2$ on the integers up to $M$ and like $\log M$ on
split primes in $(M/2,M]$.

For weights from an infinite-order unitary Hecke character
unramified at finite places and trivial on rational ideals,
the sum is eventually negative exactly when the Riemann
hypothesis holds for that character. With a suitable smooth
weight it suffices to test the sign at $M=r^j$ for a fixed
$1<r<2$. In fact every sufficiently large interval
$[N,N(\log N)^2]$ of scales detects the rightmost zero
exponent through its largest positive observation.
\end{abstract}

\section{What survives when we keep only one prime?}
For a positive integer \(N\), let
\[
 L_U(N)=\sum_{\substack{\ell\mid N,\ \ell>U\\ \ell\ \mathrm{prime}}}\log\ell .
\]
If \(N<U^2\), this is either zero or the logarithm of a single prime.
For instance, work in \(K=\QQ(\sqrt2)\), put \(u=1+\sqrt2\),
and take independent \(b,c\) near \(M^2\) as specified below.
Consider
\[
 N_\pm=\Nm_{K/\QQ}\big(17^2(b\pm c)^2+u^2(b\mp c)^2\big).
\]
At \(b=c=M^2\) the ratio \(N_+/N_-\) is \(17^4\).
With \(U=M^{25/4}\) we obtain
\begin{equation}\label{example}
  \EE\big[L_U(N_+)-L_U(N_-)\big]
       =4\log17+O_\eps(M^{-1/4+\eps}).
\end{equation}
The retained prime, when present, is \(1\bmod 8\). Each retained
logarithm has size comparable to \(\log M\), yet the bias is bounded.
The estimate compares two averages. It does not predict the sign of
the difference in an individual sample.

\subsection{The experiment}
Fix a real quadratic field \(K\) with ring of integers \(\OO\).
Set \(E=K(i)\), where \(i^2=-1\). Choose a unit \(u\in\OO^\times\)
and an odd positive integer \(a\) whose prime divisors are \(1\bmod4\).
We assume
\[
 a>\max_{\sigma:K\hookrightarrow\RR}|\sigma u|,\qquad
 a^2+u^2\notin4\OO_{\pp}\quad(\pp\mid2).
\]
One may take \(u=1,\ a=5\) in every field. Nonconstant choices of
\(u\) are available by taking a positive power of a fundamental unit
congruent to \(1\bmod4\), then taking \(a\) large enough.
The example above also satisfies the condition at 2.

For \(M\to\infty\), let \(A\) be the integer nearest to \(M^2\)
among those congruent to \(1\bmod4\), with ties broken downwards.
Put \(H=M^{15/8}\). Use the two real embeddings as coordinates on
\(\OO\). Choose a fixed nonnegative smooth function \(\omega\) of
compact support on \(\RR^2\), positive near zero and invariant under
interchange of coordinates. Draw \(b,c\) independently by the rule
\begin{equation}\label{experiment}
 b=A+4x,\qquad
 \PP(x=v)=\frac{\omega(v/H)}{\sum_{w\in\OO}\omega(w/H)}
 \quad(v\in\OO).
\end{equation}
The notation \(v/H\) uses both embeddings. For large \(M\), both
coordinates of \(b\) and \(c\) are positive. Each atom has mass
\(O(H^{-2})\). The constants below may depend on \(K,u,a,\omega\).

Given positive integers \(m,n\le M\), put
\(p=m/(m,n)\), \(q=n/(m,n)\), and
\[
 \lambda=a+iu,\qquad \mu=a-iu,\qquad
 z_\pm=\lambda p b\pm\mu q c,\qquad N_\pm=|\Nm_{E/\QQ}z_\pm|.
\]
Here \(p,q\) need not be primes. The two norms are positive since
\(\lambda/\mu\notin K\). They are \(O(M^{12})\).
We use the symmetric matrix
\[
 B_{mn}=\EE[L_U(N_+)-L_U(N_-)],\qquad U=M^{25/4}.
\]
Interchanging \(b,c\) and conjugating \(i\) proves symmetry.
Define
\begin{equation}\label{kernel}
 \bk(t)=\sum_{\sigma:K\hookrightarrow\RR}
     2\artanh(\kappa_\sigma\sech t),\qquad
 \kappa_\sigma=\frac{a^2-(\sigma u)^2}{a^2+(\sigma u)^2}\in(0,1).
\end{equation}
The central log ratio, obtained by setting \(b=c=A\), is
\(\bk(\log(m/n))\). Its diagonal value is
\(k_0=\bk(0)=4\log a\) since \(|\Nm_{K/\QQ}u|=1\).

\subsection{Main results}
The first two theorems allow arbitrary real weights. The next three
ask what happens when a Hecke character supplies the weights.
For any real sequence \(y=(y_m)_{1\le m\le M}\), put
\[
 Q=\sum_m y_m^2,\qquad
 \bJ(y)=\sum_{m,n}y_my_n\bk(\log(m/n)),\qquad
 \bR(y)=\sum_{m\ne n}y_my_n B_{mn}.
\]
The two sums count ordered pairs.

\begin{thm}[One prime per sign]\label{main}
Every prime counted by \(L_U(N_\pm)\) splits completely in \(E\)
for large \(M\). Uniformly for \(m,n\le M\),
\[
 B_{mn}=\bk(\log(m/n))+O_\eps(M^{-1/4+\eps}).
\]
Moreover \(\bJ(y)\ge0\), and simultaneously for all real \(y\),
\begin{equation}\label{transfer}
 \boxed{\quad
 |\bR(y)+k_0 Q-\bJ(y)|
 \ll_\eps M^{-1/4+\eps}\big(\bJ(y)+Q\big).\quad}
\end{equation}
For either sign and fixed \(6<s<t\le25/4\), the probability that
the largest prime factor of \(N_\pm\) lies in \((M^s,M^t]\) is
\begin{equation}\label{dist}
 4\!\!\sum_{\substack{M^s<\ell\le M^t\\\ell\ \mathrm{splits\ completely\ in}\ E}}
 \frac1\ell+O_\eps(M^{-5/4+\eps})=\log(t/s)+o(1).
\end{equation}
\end{thm}

Entrywise approximation alone would lose a factor \(M\) in
\eqref{transfer}. We pay the arithmetic error entry by entry, but
average the real perturbation only after forming a nonnegative square.

Write $R$ for the matrix of $\bR$, and $R_{\rm sp}$ for its
restriction to split rational primes in $(M/2,M]$. Let $n(B;v)$ count
eigenvalues strictly greater than $v$, with multiplicities.
Set
\[
 \theta_\sigma=2\arctan(|\sigma u|/a),\qquad
 \theta=\min_\sigma\theta_\sigma,\qquad
 \ell=\log 2,\qquad b_*=\exp(\pi\ell/\theta).
\]
In particular $0<\theta<\pi/2$. Use the modulus convention for
the complete elliptic integral
\[
 \Eli(k)=\int_0^{\pi/2}\frac{\dd v}{\sqrt{1-k^2\sin^2v}},
 \qquad \mathcal V=\frac{\pi\Eli(1/b_*)}{\Eli(\sqrt{1-b_*^{-2}})}.
\]
\begin{thm}[Positive directions]\label{rank}
Write $T=\log M$ and $D=(T-\log(1+v))_+$.
Uniformly for $v\ge0$ one has
\begin{align}
 n(R;v)&=\frac{D^2}{2\pi\theta}+O(T\log T),\label{all}\\
 n(R_{\rm sp};v)&=\frac{D}{2\mathcal V}+O(\log T).\label{sp}
\end{align}
The constants in the errors may depend on the fixed data.
\end{thm}
For instance, with $u=1+\sqrt2$ and $a=17$ in $\QQ(\sqrt2)$,
the two leading terms at $v=0$ are approximately
$3.26664(\log M)^2$ and $4.66898\log M$. The angular parameter
$\theta$ controls the decay of the Fourier transform. On a fixed
interval of primes the endpoints of that interval also affect the
answer. We retain an explicit set of sufficient moment conditions
in \eqref{polys} below.

\paragraph{The size of a typical positive eigenvalue.}
List the eigenvalues in decreasing order. For a fixed $0<u<1$
take index $j=\lfloor uT^2/(2\pi\theta)\rfloor$ in the full matrix
and $j'=\lfloor uT/(2\mathcal V)\rfloor$ on the split primes. Then
\[
 \log\lambda_j(R)=(1-\sqrt u)T+O_u(\log T),\qquad
 \log\lambda_{j'}(R_{\rm sp})=(1-u)T+O_u(\log T).
\]
Indeed, in \eqref{all} set $D=\sqrt u\,T\pm A\log T$ and in
\eqref{sp} set $D=uT\pm A\log T$. For large fixed $A$ the counts
straddle the specified indices, and both thresholds tend to infinity.
At the halfway point the two exponents are $1-1/\sqrt2$ and $1/2$.

Counting the positive directions leaves a second question. How much
of a given sequence lies in those directions? For one natural
sequence, the answer depends on the zeros of a Hecke function.

Let \(\chi\) be a unitary Hecke character of \(K\), unramified at
all finite places, trivial on positive rational principal ideals and
of infinite order. For a fixed nonzero real \(w\in C_c^\infty((1/2,1))\)
use weights supported on split primes,
\begin{equation}\label{weights}
 y_p=\frac{\log p}{\sqrt M}\,w(p/M)
              \big(\chi(\pp)+\chi(\bar\pp)\big),\qquad
 p\OO=\pp\bar\pp .
\end{equation}
The two terms in parentheses are complex conjugates. Write
\(\beta=\sup_\rho\re\rho\) over the nontrivial zeros of \(L_K(s,\chi)\).

\begin{thm}[A sign criterion]\label{hecke}
For \eqref{weights} and \(M\) tending to infinity through real values,
\[
 \limsup_{M\to\infty}
 \frac{\log(1+\max(\bR(y),0))}{\log M}=2\beta-1 .
\]
All nontrivial zeros lie on the critical line if and only if
\(\bR(y)<0\) for all sufficiently large \(M\). In that case
\[
 \bR(y)=-k_0 Q+O(1),\qquad
 Q\sim\log M\int_{1/2}^1 w(v)^2\dd v .
\]
\end{thm}

The input to this test is a comparison of two prime factors.
One need not evaluate a linear character sum to apply it. Removing
the diagonal matters even on the critical line, where the negative
term grows like $\log M$. The criterion leaves a bound to prove.
For instance,
\(\bR(y)\ll_\eps M^{2/3+\eps}\) would give \(\beta\le5/6\),
but the dimension estimate alone cannot supply this upper bound.

Write $\bR(M)=\bR(y)$ with the weights \eqref{weights}.
Given $1<r<2$, choose a fixed real smooth
function $w$ supported on a compact subset of $(1/2,1)$ such that
\begin{equation}\label{partition}
             \sum_{j\in\ZZ}w(v/r^j)=1\qquad(v>0).
\end{equation}
For example take a nonnegative smooth bump in $(1/2,1)$ positive on
a closed subinterval of endpoint ratio greater than $r$, and divide
it by the sum of its dilates in \eqref{partition}.
\begin{thm}[Geometric sampling]\label{tb}
For $M_j=r^j$,
\[
 \limsup_{j\to\infty}
     \frac{\log(1+\max(\bR(M_j),0))}{\log M_j}=2\beta-1 .
\]
The Riemann hypothesis for this character holds if and only if
$\bR(M_j)<0$ for every sufficiently large $j$.
\end{thm}
For example, we can test the sign at $M=(3/2)^j$.
This takes only $O_r(\log X)$ scales up to $X$. The choice
\eqref{partition} is part of the assertion. The continuous criterion
of Theorem~\ref{hecke} allows any nonzero smooth weight supported
in the indicated interval.

Theorem~\ref{block} below bounds the wait between large values.
For example, if there is a zero to the right of $5/6$, every
sufficiently large block $[N,N(\log N)^2]$ contains a sampled
$M$ with $\bR(M)>M^{2/3}$.

\subsection{Related work}
Large prime factors of binary forms were studied by Greaves
\cite{Greaves}. For quartics in one variable, Dartyge and Maynard
\cite{DM} prove a positive-proportion result in the cyclic and
dihedral cases. Our inputs are two independently perturbed quadratic
integers. We estimate a signed difference of logarithms, and our
probability formula covers a specified interval above the square root
of the norm bound. It does not give the full law of the largest factor.
Pouly \cite{Pouly} considers correlations of affine forms with weights
on their large factors. Here the arbitrary weights are on the two
integer labels, before the prime factors are observed.

Our treatment of exceptional congruences uses the short-vector method
in the study of binary forms by Daniel \cite{Daniel} and Irving
\cite{Irving}. Frei and Sofos \cite[Section 2]{FS} study congruence
lattices over number fields in their work on divisor sums. Two earlier papers of the author use a separation of
clusters on a line \cite{Multiple} and determinant spacing in lattices
\cite{Quartic}. Here we count small Fourier frequencies by sending them
back to integral vectors. The norm of each such vector bounds the
total logarithmic weight of the moduli that can occur. This gives
enough precision to keep just one large prime.

For comparison with Theorem~\ref{rank}, Pushnitski \cite{Push}
studies matrices with entries of the form
\((mn)^{-1/2}f(\log(m/n))\). Our unweighted matrix has a fixed
diagonal removed, and we also restrict it to prime indices.
The author's earlier criterion \cite{Short} involves a short ideal
factor and, in a separate example, signs of traces of pairs of split
primes. We use a single smooth prime sum and the largest
prime factors of two auxiliary norms. The sampling proof uses
a partition of unity and analytic functions of the logarithm.
For a Cauchy matrix on separated sets the singular value estimates
of Beckermann and Townsend \cite{BT} and the kernel approximation
of Moussa \cite{Mou} explain the appearance of elliptic integrals.
Here we need lower bounds for prescribed discrete samples as well
as upper bounds, and the density of integer labels varies across
the full logarithmic interval.

\section{From a norm to its largest prime factor}
For the next two sections we allow more general scales. We assume
\(A\equiv1\bmod4\), \(1\le H=o(A)\), \(A\) at most a fixed power of
\(M\), and
\[
 V=C(AM)^4,\qquad \sqrt V<U<V .
\]
Choose \(C\) large enough for \(N_\pm\le V\) on the support. All
lengths of elements of \(K\) are measured by the maximum of their
two absolute real values, denoted by \(\|\cdot\|\). For pairs take
the larger length. The same convention applies to vectors in
\(K\otimes\RR\).

\subsection{Local equations}
At each prime ideal \(\qq\) above an odd prime \(\ell\), write
\(f\) for the residue degree. If \(-1\) is a square in the residue
field, each of its two roots lifts uniquely to \(\OO_\qq\).
For each choice of root \(i_\qq\), each \(j\ge1\), and either sign,
consider the event
\begin{equation}\label{cong}
  L b+R c\equiv0\pmod{\qq^j},\qquad
  L=(a+i_\qq u)p,\qquad R=\pm(a-i_\qq u)q .
\end{equation}
Its contribution to \(\log N_\pm\) is \(f\log\ell\) when the event
occurs. This follows by factoring the relative norm over \(K_\qq\).
We call each choice of \(\qq,i_\qq,j\) a layer, of size
\(d=\Nm\qq^j=\ell^{fj}\).

At the remaining odd places \(-1\) is a nonsquare and \(a,u\) are
units. Indeed every prime dividing \(a\) is \(1\bmod4\).
Writing \(x=pb,\ y=qc\), the relative norm is
\[
             a^2(x\pm y)^2+u^2(x\mp y)^2 .
\]
Its valuation is \(2\min(\ord_\qq x,\ord_\qq y)\) for both signs,
since 2 is a unit. At a place above 2, when \(p,q\) are odd,
one of \(x+y,x-y\) is twice a unit and the other is divisible by 4.
Either norm then has valuation \(\ord_\qq 4\). If one of \(p,q\)
is even, both expressions are congruent to \(a^2+u^2\bmod4\),
so the assumed condition at 2 again gives equal valuations.
Thus only \eqref{cong} contributes to the log ratio.

Let \(g=\min(\ord_\qq L,\ord_\qq R)\). It is independent of the
sign and uniformly bounded, and is zero outside a fixed set. Indeed,
\(p,q\) are coprime and the two factors \(a\pm i_\qq u\) have
product \(a^2+u^2\). If \(j\le g\) the test is automatic. Otherwise
divide both coefficients locally by a uniformizer to power \(g\)
and put \(I=\qq^{j-g}\). Denote the new coefficients by \(L',R'\).
At least one is a unit. The density for independent uniform inputs
modulo \(I\) is \(1/\Nm I\). We denote this density by \(d_0^{-1}\),
using \(d_0=1\) for the automatic tests. In all cases \(d_0\asymp d\).

\subsection{A sum of errors over the smaller layers}
\begin{lemma}\label{small}
For either sign, uniformly in the two labels and \(2\le D\le V\),
\[
 \sum_{d\le D} f\log\ell\,
 \left|\PP\big(\eqref{cong}\big)-\frac1{d_0}\right|
       \ll \frac{D\log(2M)}{H^4}.
\]
The sum is over layers, including all prime powers in range.
\end{lemma}

\begin{proof}
Let \(\Delta\) be the discriminant of \(K\) and
\(\theta=\sqrt\Delta\). The trace dual of \(\OO\) is
\(\theta^{-1}\OO\), as one checks on an integral basis. The additive
characters modulo \(I\) therefore have the form
\[
    v\longmapsto \exp(2\pi i\Tr_{K/\QQ}(\tau v/\theta)),
           \qquad \tau\in I^{-1}/\OO .
\]
Products of \(\tau\) with local coefficients are interpreted modulo
\(\OO\) using representatives of the coefficients in \(\OO/I\).
If \(\rho\) is the distance of a frequency \(\tau\) to \(\OO\) in
the two embeddings, then for every fixed \(J\ge1\)
\begin{equation}\label{decay}
 \left|\EE \exp(2\pi i\Tr_{K/\QQ}(\tau x/\theta))\right|
          \ll_J (1+H\rho)^{-J}
\end{equation}
for \(x\) in \eqref{experiment}. In integral coordinates at least
one frequency has distance \(\gg_K\rho\) from the nearest integer,
by the dual basis formula. Taking \(J\) finite differences along
that coordinate costs \(O_J(H^{2-J})\) before normalization.
The denominator in \eqref{experiment} is \(\asymp H^2\).
This proves \eqref{decay}, using the trivial bound for small \(\rho\).

Group \(d\) in \(D_1/2<d\le D_1\). By character orthogonality the
zero frequency gives the stated uniform density. For each nonzero
frequency choose shortest representatives \(X,Y\) modulo \(\OO\)
of \(4\tau L',4\tau R'\) respectively, breaking ties consistently.
Set \(\rho=\max(\|X\|,\|Y\|)\). The contribution in absolute value
is \(O_J(D_1^{-1}(1+H\rho)^{-J})\) by independence. The translation
by \(A\) only changes the phase.

We count how often both representatives can be small.
Choose once per layer a nonzero \(\alpha\in I\) with
\(\|\alpha\|\ll\sqrt{D_1}\). This follows by reducing a square of
more than \(\Nm I\) integer coordinate pairs modulo \(I\) and taking
a difference. Form the integral pair
\[
                 v=(\alpha Y,-\alpha X)\in\OO^2.
\]
Since \(4\) and one coefficient are units, \(v\ne0\) and the map
from frequencies to \(v\) is injective within the layer.
Also \(L'Y-R'X\) is locally integral, so \(v\) satisfies the
\emph{original} congruence \eqref{cong} with \(b,c\) replaced by
\(v_1,v_2\). In particular,
\begin{equation}\label{divides}
       d\ \big|\ \big|\Nm_{E/\QQ}(\lambda p v_1\pm\mu q v_2)\big|.
\end{equation}
This follows because the chosen local root defines a degree-one
extension above \(\qq\) in \(E/K\). The integer on the right is nonzero, since \(\lambda/\mu\notin K\).
For \(\rho\le R_0\) we have \(\|v\|\ll\sqrt{D_1}R_0\), giving
\(O(D_1^2R_0^4)\) possible nonzero pairs. The bound also holds below
unit scale by discreteness. We need only bounded \(R_0\), since the
representatives lie in a fixed bounded region. For each \(v\) the
total weight \(f\log\ell\) of the layers in \eqref{divides} is
\(O(\log(2M))\). Indeed the norm is polynomially bounded in \(M\)
and there are at most four branches per rational prime.

Take first \(\rho\le H^{-1}\), then double the radius. With \(J>4\)
the resulting geometric series costs
\(O(D_1 H^{-4}\log(2M))\). Summing over the dyadic groups proves
the lemma.
\end{proof}

\subsection{Large powers and the single remaining prime}
\begin{lemma}\label{powers}
For either sign, the total expected logarithmic weight of the layers
with \(U<d\le V\) and \(fj\ge2\) is
\[
 \ll \frac{(\log(2M))^3}{H^4}
      \left(\frac{A^4}{\sqrt U}+A^2 M^2\right).
\]
\end{lemma}
\begin{proof}
For one layer let \(\Lambda\subset\OO^2\) be its lattice of solutions
and choose a shortest nonzero \(v\), of length \(m_0\).
The linear map modulo \(I\) is onto because one coefficient
is a unit. Thus \(\Lambda\) has index \(d_0\) in \(\OO^2\).
The samples are in translated boxes of side \(O(H)\), but their
centres can be of size \(A\). For packing use the larger box
\(\|w\|\ll A\) about the origin. If a layer contributes, it
contains a nonzero sample, so \(m_0\ll A\).
Equation \eqref{divides} gives \(d\ll (M m_0)^4\).

For every other solution \(w\) the determinant
\(v_1w_2-v_2w_1\) belongs to \(I\). To see this, eliminate the coordinate with a
unit coefficient after division by the common local factor.
Inside \(\|w\|\ll A\) the determinant has size \(O(m_0A)\).
Two different values are separated by \(\gg\sqrt d\), since a
nonzero element of \(I\) has absolute norm at least \(d_0\asymp d\).
Thus there are \(O(1+m_0^2 A^2/d)\) possible values.
Fixing the determinant imposes one nontrivial linear equation
in each of the two real embeddings. Hence the solutions lie in
a translate of a real two-dimensional plane. Two distinct
solutions differ by a nonzero element of \(\Lambda\), so the
spacing there is at least \(m_0\).
There are \(O(1+A^2/m_0^2)\) such points. This last count includes
the solutions on the line over \(K\) through \(v\).

In their product, \(1\ll A^2/m_0^2\),
\(m_0^2 A^2/d\ll A^4/d\) and
\(A^2/m_0^2\ll A^2M^2/\sqrt d\) by \eqref{divides}. Thus
\begin{equation}\label{packing}
 \PP\big(\eqref{cong}\big)
 \ll H^{-4}\left(\frac{A^4}{d}+\frac{A^2 M^2}{\sqrt d}\right).
\end{equation}
Here we used the mass bound for the \emph{pair} of inputs.
There are \(O(\sqrt T\log(2T))\) prime powers of exponent at least
two up to \(T\), each with boundedly many branches. Sum
\eqref{packing} dyadically with the logarithmic weights.
\end{proof}

Put
\begin{equation}\label{err}
 \mathcal E=\frac{(\log(2M))^3}{H^4}
            \left(U+\frac{A^4}{\sqrt U}+A^2M^2\right).
\end{equation}
Subtracting the two signs in Lemma~\ref{small} cancels their uniform
densities. Lemma~\ref{powers} removes the remaining higher powers
and the residue-degree-two primes. The surviving layers have
\(d=\ell>U\). They are unramified, have residue degree one in \(K\),
and admit a square root of \(-1\). Thus \(\ell\) splits completely
in \(E\). Conversely a rational prime above \(U\) dividing either
norm can only arise this way, since its square would exceed \(V\).
It occurs once. We conclude that
\begin{equation}\label{identity}
        B_{mn}=\EE\log(N_+/N_-)+O(\mathcal E).
\end{equation}

At the stated scales \(\mathcal E\ll M^{-5/4}(\log(2M))^3\).
For the interval in \eqref{dist} apply Lemma~\ref{small} to either
sign separately and just to the layers with \(d=\ell\) in the
interval. Each of the four branches has density \(1/\ell\).
The events are disjoint since \(M^{2s}>V\) for large \(M\).
Any prime in the interval that divides the norm is its largest prime.
This proves the first equality in \eqref{dist}. The second follows
by partial summation of the prime number theorem in fixed arithmetic
progressions, since the completely split primes of the biquadratic
field have density \(1/4\).

\section{Summing the bias with arbitrary signs}
At the embedding \(\sigma\) the relative norm in the numerator of
\(N_+/N_-\) is
\(a^2(x+y)^2+(\sigma u)^2(x-y)^2\), where \(x=p\sigma b,\ y=q\sigma c\).
The denominator interchanges \(x+y\) and \(x-y\). Dividing by
\((a^2+(\sigma u)^2)(x^2+y^2)\) gives the contribution
\[
 K_\sigma(\log(m/n)+\log(\sigma b/\sigma c)),\qquad
 K_\sigma(t)=2\artanh(\kappa_\sigma\sech t)
\]
to the log ratio. The perturbation has mean zero and size \(O(H/A)\).
The second derivatives of the kernels are bounded. Consequently
\eqref{identity} has main term \(\bk(\log(m/n))\) with error
\(O(\mathcal E+(H/A)^2)\). This proves the entrywise statement,
including \eqref{example}.

\subsection{Why signed weights are allowed}
With our Fourier convention \(\sech t\) is the characteristic
function of the probability density \(1/(2\cosh(\pi x/2))\).
This follows by integrating \(\exp(-ixt)/\cosh t\) around a
rectangle of height \(i\pi\), with the pole at \(i\pi/2\).
In particular
\[
 K_\sigma(t)=2\sum_{j\ge0}
     \frac{\kappa_\sigma^{2j+1}}{2j+1}\sech^{2j+1}t
     =\int_\RR e^{itx}\dd\nu_\sigma(x)
\]
for a finite positive measure. It has an exponential moment because the
moment generating function of the displayed probability density is
continuous at zero, so for some \(c>0\) its values at \(\pm c\)
are less than \(1/\kappa_\sigma\). Sum the moments of the convolution
powers. Writing \(\nu=\sum_\sigma\nu_\sigma\), the first terms also give
\begin{equation}\label{density}
    \dd\nu(x)\gg e^{-\pi |x|/2}\dd x,\qquad
    \int e^{c|x|}\dd\nu(x)<\infty .
\end{equation}

Put \(T_y(x)=\sum_m y_m m^{ix}\) and
\(\bJ_{\rm av}=\sum_{m,n}y_my_n\EE\log(N_+/N_-)\).
Independence and identical laws give
\begin{align}
 \bJ(y)&=\int |T_y(x)|^2\dd\nu(x),\label{J}\\
 \bJ_{\rm av}&=\sum_\sigma\int |T_y(x)|^2
          \big|\EE(\sigma b/A)^{ix}\big|^2\dd\nu_\sigma(x).\label{Jav}
\end{align}
The multiplier is between zero and one. Its distance from one is
\(O(x^2(H/A)^2)\), by using the independent copy \(c\) and
\(1-\cos v\le v^2/2\). For any fixed \(D>0\), split the integral
at a sufficiently large multiple of \(\log(2M)\). The tail is
\(O_D(M^{-D}Q)\) by \eqref{density} and \(|T_y|^2\le MQ\). Thus
\[
 0\le\bJ-\bJ_{\rm av}
 \ll_D (H/A)^2\log^2(2M)\bJ+M^{-D}Q .
\]
The entrywise arithmetic error in \eqref{identity} costs at most
\(M\mathcal E Q\), by Cauchy--Schwarz. Finally all \(B_{mm}\) are
equal, because \(p=q=1\) on the diagonal. Subtracting this diagonal
yields
\begin{equation}\label{gen}
 |\bR+k_0 Q-\bJ|
 \ll_D (H/A)^2\log^2(2M)(\bJ+Q)+(M\mathcal E+M^{-D})Q.
\end{equation}
Substitution proves Theorem~\ref{main}.

\paragraph{Smaller perturbations in absolute size.}
For \(0<\eta<1/20\) take instead
\[
 A\asymp M^{3/2+3\eta},\qquad H=M^{3/2+2\eta},\qquad
 U=M^{5+13\eta/2}.
\]
Now \(U^2/V\gg M^\eta\). In \(M\mathcal E\) the three powers of
\(M\), before logarithms, are
\(-3\eta/2,-3/2+3\eta/4,-2\eta\) in the exponent.
Hence \eqref{transfer} holds with \(M^{-\eta}\) in place of
\(M^{-1/4+\eps}\). The proof needs only atom and support bounds
and \eqref{decay} for one fixed \(J>4\).
For example one can use the sum of a fixed number \(J>4\) of
independent uniform boxes in integral coordinates. Bound a geometric
sum in one coordinate and raise to the \(J\)-th power.
In \(\QQ(\sqrt2)\) the basis \(1,\sqrt2\) also gives conjugation
invariance for these boxes.

\begin{cor}[Cancellation before the last prime]\label{marked}
In these smaller boxes let \(U_0=M^{3+3\eta}\) and \(U_1=M^{5+13\eta/2}\).
For a prime ideal \(\mathfrak P\) of \(E\) above a completely split
rational prime \(\ell\), write
\[
 D_{mn}(\mathfrak P)=\PP(\mathfrak P\mid z_+)-\PP(\mathfrak P\mid z_-).
\]
Even if each pair uses different real coefficients
\(|a_{mn}(\mathfrak P)|\le1\), we have
\[
 \left|\sum_{m\ne n} y_my_n
    \sum_{\substack{U_0<\ell\le U_1\\\ell\ {\rm completely\ split}}}
    \log\ell\sum_{\mathfrak P\mid\ell}
      a_{mn}(\mathfrak P) D_{mn}(\mathfrak P)\right|
       \ll_\eta M^{-3\eta/2}\log(2M)\,Q .
\]
\end{cor}
\begin{proof}
Each ideal gives a first layer of \eqref{cong}. Its density is
the same for both signs. Apply Lemma~\ref{small} separately to
the two deviations from that density, with \(D=U_1\).
The total is \(O(U_1 H^{-4}\log(2M))\) per pair, and
\((\sum|y_m|)^2\le MQ\). The coefficients must be the same
for both signs. Below \(\sqrt V\) two ideals above the same
rational prime can contribute, which is why we count each ideal.
\end{proof}

\subsection{The character formula and its diagonal}
There is an exact way to see why the diagonal must be removed
\emph{after} averaging. For a completely split \(\ell>U\) choose one
reduction \(b_s\) of \(b\) in \(\mathbb F_\ell\). For a multiplicative
character \(\psi\) modulo \(\ell\), extended by zero at zero, put
\[
 W_\ell(\psi)=|\EE\psi(b_s)|^2,\qquad
 c_\ell(\psi)=\sum_{\alpha}\re\psi(\alpha),\qquad
 \alpha=-\frac{a-iu}{a+iu}\pmod\ell .
\]
The sum uses all four reductions of \(E\), with multiplicities.
The law of \(b\) is conjugation invariant, so \(W_\ell\) is independent
of the reduction. At large \(\ell\) all the ratios are units.
We have
\begin{equation}\label{odd}
 \bR(y)=\sum_{\substack{U<\ell\le V\\\ell\ {\rm completely\ split}}}
 \frac{2\log\ell}{\ell-1}
 \sum_{\psi(-1)=-1}c_\ell(\psi)W_\ell(\psi)
 \left(\left|\sum_m y_m\psi(m)\right|^2-Q\right).
\end{equation}
Indeed, \(\ell>M\) allows us to restore \(m,n\) for \(p,q\).
The difference of the tests \(mb_s=\pm\alpha nc_s\) vanishes if
either multiplier reduces to zero, including when both vanish.
Otherwise odd-character orthogonality gives the difference. Average
the two independent multipliers, pair the inverse rotations, and
remove \(m=n\). This proves \eqref{odd}.

Without \(W_\ell\) the sum of \(c_\ell\) over the odd characters
is zero for large \(\ell\), since no rotation is \(1\) or \(-1\).
With \(W_\ell\), the sum of the coefficients of the squares in
\eqref{odd}, including the outer weights, is \(B_{11}=k_0+
O_\eps(M^{-1/4+\eps})\). This follows by using just one label in
the formula before diagonal subtraction.

\section{From the prime average to a Cauchy matrix}
For labels $m$ write $x_m=\log m$ and put
\[
 K_{mn}^*=\bk(x_m-x_n),\qquad
 \bk(x)=\sum_\sigma\log\frac{\cosh x+\cos\theta_\sigma}
                                 {\cosh x-\cos\theta_\sigma},
 \qquad k_0=\bk(0)=4\log a .
\]
The only arithmetic input needed for Theorem~\ref{rank} beyond
prime counting is the signed transfer in Theorem~\ref{main}.
In the order of quadratic forms it gives, for $\delta=M^{-1/5}$
and all sufficiently large $M$,
\begin{equation}\label{formtransfer}
 (1-\delta)K^*-(k_0+\delta)I
       \ \le R\le\
 (1+\delta)K^*-(k_0-\delta)I .
\end{equation}
It applies also after restriction to any subset of the labels.

Write $a_0=\pi/(2\theta)$ and let $C$ have entries
$\Ck(x_m-x_n)$ where $\Ck(x)=\sech(a_0x)$. For each fixed $B>0$
there are positive constants $c_B,C_0$ such that
\begin{equation}\label{sand}
      \frac{c_B}{T}C-M^{-B}I \ \le K^*\le C_0 C .
\end{equation}
Indeed, with $\widehat f(t)=\int f(x)e^{-itx}\dd x$,
\[
 \widehat{\bk}(t)=\sum_\sigma
 \frac{2\pi\sinh((\pi/2-\theta_\sigma)t)}
      {t\cosh(\pi t/2)}
 \asymp\frac{e^{-\theta|t|}}{1+|t|},
 \qquad
 \widehat{\Ck}(t)=2\theta\sech(\theta t).
\]
For the first identity, integrate in the angle from $\theta_\sigma$
to $\pi/2$ after using
\[
 \int_{\RR}\frac{\sin b\,e^{-itx}}{\cosh x+\cos b}\dd x
     =\frac{2\pi\sinh(bt)}{\sinh(\pi t)}
 \qquad(0<b<\pi).
\]
A rectangle of height $2\pi i$ gives this last formula from the poles
at $i(\pi\pm b)$, with the value at $t=0$ obtained by continuity.
The formula for $\Ck$ follows by taking $b=\pi/2$ and rescaling.
Fourier inversion tests the densities against
$|\sum_m y_m e^{it x_m}|^2/(2\pi)$. For the lower estimate restrict
to $|t|\le A_B T$. In the omitted part the bound
$|\sum_m y_m e^{it x_m}|^2\le M\sum_m|y_m|^2$ allows $A_B$ large
enough for \eqref{sand}.

Consequently there are fixed $c,C_1>0$ such that, on either set
of indices, for $v\ge0$,
\begin{equation}\label{reduce}
 n(C;C_1T(1+v))\le n(R;v)\le n(C;c(1+v)).
\end{equation}
We next count the eigenvalues of $C$ above a threshold $z\ge c$.
Write $L=\log z$ and $D_z=(T-L)_+$. Changing $L$ by $O(\log T)$
is within the error terms of Theorem~\ref{rank}.

\subsection{An estimate from both sides}
The function
\[
 f(x)=-\log|\tanh(a_0 x)|,\qquad f(0)=+\infty,
\]
is even and strictly decreasing for $x>0$. It has a logarithmic
singularity at zero and decays exponentially at infinity. Define
$G=\int_\RR f(x)\dd x$. Expanding
$\log((1+e^{-2a_0 x})/(1-e^{-2a_0 x}))$ on the positive half-line
gives
\begin{equation}\label{mass}
                 G=\frac{\pi^2}{4a_0}=\frac{\pi\theta}{2}.
\end{equation}

\begin{lemma}\label{points}
Suppose $s_1<\cdots<s_k$ are real points.
\begin{enumerate}
\item If $\sum_m\exp(-2\sum_j f(x_m-s_j))<z$, then $n(C;z)\le k$.
\item Suppose $k=O(T^2)$, the gaps between successive $s_j$ are
$\gg T^{-2}$, and for each $s_j$ there are $b_j\ge1$ distinct
available labels with $|x_m-s_j|\le T^{-8}$. If
\[
   \sum_{j=1}^k \frac{\exp(2\sum_{i\ne j}f(s_j-s_i))}{b_j}
                 <\frac{1}{2z},
\]
then $n(C;z)\ge k$ for all sufficiently large $T$.
\end{enumerate}
\end{lemma}

\begin{proof}
Because $\Ck(x-y)=2\sqrt{uv}/(u+v)$ for
$u=e^{2a_0x}$, $v=e^{2a_0y}$, the Cauchy determinant identity gives
\[
 \det[\Ck(d_i-e_j)]_{i,j=1}^k
 =\frac{\prod_{i<j}\sinh(a_0(d_j-d_i))\sinh(a_0(e_j-e_i))}
       {\prod_{i,j}\cosh(a_0(d_i-e_j))}.
\]
This identity also follows by clearing the denominators in
$\det[(u_i+v_j)^{-1}]$ and extracting the two Vandermonde factors.
The kernel has a Gram representation by its positive Fourier
density. Project its vectors onto those at $s_1,\ldots,s_k$.
Append $x$ to the $k$ nodes. The ratio of the new Gram determinant
to the old one is the squared distance from the span. In the formula
above each old node contributes a squared hyperbolic sine divided by
a squared hyperbolic cosine, and the new diagonal factor is one.
Thus the squared distance is $\prod_j\tanh^2(a_0(x-s_j))$, also
zero at a node.
The residual Gram matrix is positive and its trace is the sum in
part 1. The projected part has rank at most $k$, proving the upper
bound.

For part 2, compress $C$ to the normalized indicators of the $k$
clusters. The compressed matrix is $B_{ij}=\sqrt{b_i b_j}\,
\EE\Ck(d_i-e_j)$, where $d_i,e_i$ are independent uniform points
of cluster $i$, all choices independent. By multilinearity in rows
and columns, $\det B=(\prod b_i)\EE\det[\Ck(d_i-e_j)]$, and the
same rule holds for each principal minor. Each mixed determinant
is positive by the ordering of the clusters. Its ratio to the minor
deleting $j$ equals
\[
 \Ck(d_j-e_j)\prod_{i\ne j}
 \frac{\sinh(a_0(d_j-d_i))\sinh(a_0(e_j-e_i))}
      {\cosh(a_0(d_j-e_i))\cosh(a_0(d_i-e_j))}.
\]
The logarithm differs from $-2\sum_{i\ne j} f(s_j-s_i)$ by
$O(k T^2 T^{-8})=o(1)$ uniformly. Indeed the logarithmic derivative
of $|\sinh(a_0 x)|$ is $O(T^2)$ on the gaps and that of $\cosh(a_0 x)$
is bounded. Comparing before averaging gives
\[
  (B^{-1})_{jj}
   \le (1+o(1)) b_j^{-1}\exp(2\sum_{i\ne j}f(s_j-s_i)).
\]
Thus $\Tr B^{-1}<1/z$ and the least eigenvalue of $B$ is greater than
$z$. The variational principle proves the claim.
\end{proof}

Here is the discretization used in both applications. Let $\lambda$
be a nonatomic measure on an interval, of total mass $O(T^2)$.
Take points where the cumulative mass is $j-1/2$,
$1\le j\le\lfloor\lambda(\RR)\rfloor$, using the leftmost choice
when needed. Their counting measure and $\lambda$ differ on any
interval by at most two. In both applications
\begin{equation}\label{spacing}
        \lambda([x-h,x+h])\ll T\sqrt h
                  \qquad(0<h\le1).
\end{equation}
This gives gaps $\gg T^{-2}$ between consecutive points.
Uniformly for all real $x$ we have
\begin{align}
 \sum_i f(x-s_i)&\ge \int f(x-s)\dd\lambda(s)-O(\log T),\label{lowerpot}\\
 \sum_{i\ne j} f(s_j-s_i)&\le
              \int f(s_j-s)\dd\lambda(s)+O(\log T).\label{upperpot}
\end{align}
In fact truncate $f$ at $6\log T$. Its superlevel sets are intervals,
so integration of their discrepancy costs $O(\log T)$.
The missing integral is $O(\int_{6\log T}^\infty T e^{-t/2}\dd t)$
by \eqref{spacing}. Off the diagonal, distinct nodes are far
enough apart that the truncation does not change a summand.
The constants here are uniform if the constant in
\eqref{spacing} is fixed.

\subsection{All integer labels}
If $z\ge M$, the trace bound suffices. Take $c\le z<M$. For the upper
bound put $P=A_1\log T$ and $H_0=A_2\log T$, with large fixed
constants $A_1,A_2$. Use the measure
\[
   \dd\lambda_+(s)=
       \frac{(s-L+P)_+}{2G}\,
                \mathbf1_{[-H_0,T+H_0]}(s)\dd s .
\]
Its total mass is $D_z^2/(4G)+O(T\log T)$. For $0\le x\le T$,
\[
  2\int f(x-s)\dd\lambda_+(s)
           \ge x-L+P-O(1).
\]
Indeed on the whole line one may bound the positive part below
by the linear function and use evenness and \eqref{mass}.
The omitted ends cost $O(1)$ by exponential decay, on taking $A_2$
large enough. Both this measure and the next one have density
$O(T)$ with a constant independent of $A_1,A_2$ for sufficiently
large $T$. Thus \eqref{lowerpot} gives, for $A_1$ large enough,
\[
   \sum_m\exp(-2\sum_i f(x_m-s_i))\le
          zT^{-4}\sum_{m\le M}m^{-1}<z .
\]
Lemma~\ref{points} gives the desired upper bound.

For the lower bound use instead
\[
   \dd\lambda_-(s)=
        \frac{(s-L-P)_+}{2G}\,\mathbf1_{[0,T]}(s)\dd s .
\]
Its mass is again $D_z^2/(4G)+O(T\log T)$. At a node $s_j$ in its
support,
\[
  2\int f(s_j-s)\dd\lambda_-(s)
    \le s_j-L-P+ G^{-1}\int |v| f(v)\dd v .
\]
This follows from the Lipschitz bound for the positive part. Since
$s_j\ge L+P$, a one-sided interval of length $T^{-8}$ on the left
contains $\gg e^{s_j}T^{-8}$ logarithms of integers. In particular
all $b_j$ are positive. By \eqref{upperpot} the sum in
Lemma~\ref{points}, part 2, is at most
$O(T^{10}e^{-P+O(\log T)}/z)<1/(2z)$ after increasing $A_1$.
An empty set of nodes needs no lower bound. This proves
$n(C;z)=D_z^2/(4G)+O(T\log T)$, hence \eqref{all}.

\subsection{Split primes in a fixed interval}
Translate $x_m$ by $-(T-\ell)$, so the new variable lies in
$[0,\ell]$. There is a probability measure $\mu$ on this interval
with
\begin{equation}\label{equilibrium}
 \int f(x-s)\dd\mu(s)=\mathcal V \quad(0\le x\le\ell),\qquad
 \mu([x-h,x+h])\ll\sqrt h .
\end{equation}
For completeness put $b=b_*$, $u=e^{2a_0x}$, $v=e^{2a_0s}$.
Then $f(x-s)=\log((u+v)/|u-v|)$. Use the density
\[
 \dd\mu=\frac{\dd v}{I\sqrt{(v^2-1)(b^2-v^2)}},\qquad
 I=\frac1b\Eli(\sqrt{1-b^{-2}}), \qquad 1<v<b.
\]
The substitution $v^2=1+(b^2-1)\sin^2 t$ verifies the normalization.
The endpoint singularities give the second bound in
\eqref{equilibrium}, hence continuity of the logarithmic potential
by truncation. Inside $(1,b)$ its derivative is
\[
 \frac1I\,{\rm pv}\int_1^{b^2}
       \frac{\dd y}{(y-u^2)\sqrt{(y-1)(b^2-y)}}=0 .
\]
To differentiate at an interior point, subtract the constant value
of the smooth local density on a small symmetric interval. The
remainder vanishes there to first order and the subtracted integral
can be differentiated explicitly. The principal value displayed
above follows on setting $y=v^2$. For its evaluation use
$y=(1+b^2 t^2)/(1+t^2)$, which gives the principal value of
$2\int_0^\infty ((1-u^2)+(b^2-u^2)t^2)^{-1}\dd t$.
For $0<u<1$ the same substitution gives derivative
$\pi/(I\sqrt{(1-u^2)(b^2-u^2)})$. The potential vanishes at $u=0$.
Integrating to $1$ gives $\pi\Eli(1/b)/(Ib)=\mathcal V$, as asserted.

Again take $c\le z<M$. Use $k$ quantiles of $k\mu$ with
\[
 k_+=\left\lceil\frac{D_z+A_3\log T}{2\mathcal V}\right\rceil,\qquad
 k_-=\left\lfloor\frac{(D_z-A_3\log T)_+}{2\mathcal V}\right\rfloor
\]
for the upper and lower estimates respectively. Both are $O(T)$,
so \eqref{spacing} holds. With $k_+$ nodes the sum of the squared
residuals is at most
$M\exp(-2k_+ \mathcal V+O(\log T))<z$ for large fixed $A_3$.
For $k_->0$ we use an interval of length $T^{-8}$ to either side
of each node, choosing a side inside $[0,\ell]$. It contains
$\gg M T^{-9}$ logarithms of the required primes. Indeed splitting
away from ramified primes is a fixed congruence condition. The prime
number theorem for a fixed progression, with error
$O_B(M(\log M)^{-B})$ for every fixed $B$ \cite[Chapter 5]{IK},
suffices by subtraction. With $k_-$ nodes the sum for the lower
estimate of Lemma~\ref{points} is therefore at most
\[
      O\big(T^{10} M^{-1}\exp(2k_-\mathcal V+O(\log T))\big)<1/(2z)
\]
for large $A_3$. This proves $n(C;z)=D_z/(2\mathcal V)+O(\log T)$.
Equation \eqref{reduce} completes the proof of Theorem~\ref{rank}.

\subsection{Explicit moment conditions}
We also construct a subspace on which the full energy \(\bJ\)
is small. On the chosen set of labels write \(t_m=\log m-t_0\),
with \(t_0\) the midpoint of the log interval. Let
\(L=\max(1,\max_m |t_m|)\), and here put \(T=C\log M\) with \(C\)
large enough that the contribution to \eqref{J} from \(|x|>T\)
is \(O(M^{-3}Q)\). Impose the conditions
\begin{equation}\label{polys}
      \sum_m y_m t_m^j=0\qquad (0\le j<N),\qquad
      N=\lceil C_1 LT\rceil .
\end{equation}
Taylor's integral remainder on the real axis gives
\(|T_y(x)|\le\sqrt{MQ}\,(eLT/N)^N\) for \(|x|\le T\).
For a large enough \(C_1\), \(\bJ\ll M^{-3}Q\). By \eqref{transfer}, on this subspace
$\bR=-k_0Q+O_\eps(M^{-1/4+\eps}Q)$. Hence $\bR$ is negative definite there for sufficiently large \(M\), so the
number of positive eigenvalues is at most \(N\). Here \(L\ll\log M\)
on all integers and \(L=1\) on the prime interval.

On split primes, \eqref{polys} gives \(O(\log M)\) sufficient
conditions for a negative sum. They cannot simply be imposed on
given Hecke weights. For example,
even the condition with \(j=0\) asks for cancellation in the original
prime sum.

\section{A test for the zeros of one Hecke function}
The family in Theorem~\ref{hecke} is nonempty over every real
quadratic field. Let \(\varepsilon>1\) generate the units modulo
sign, and let \(h\) be the class number. For
\(\mathfrak a^h=(\alpha)\) one example is
\[
 \chi(\mathfrak a)=|\alpha/\bar\alpha|^{i\pi/\log\varepsilon}.
\]
A unit changes the absolute ratio by an integral power of
\(\varepsilon^2\). On principal ideals the real frequencies are
\(\pm h\pi/\log\varepsilon\). The character has infinite order,
as is also seen by taking generators with positive conjugates and
ratios approaching 1 through distinct values.

We use the ordinary analytic theory of Hecke functions
\cite{Hecke,IK}. Write \(F(s)=L_K(s,\chi)\). Neither \(\chi\) nor
\(\chi^2\) is a power of the norm. On rational ideals such a power
would have to be trivial, and \(\chi\) has infinite order. Both
functions are entire and nonvanishing on the line \(\re s=1\).
The nontrivial zeros of \(F\) are symmetric about the critical line,
with \(O_\chi(\log(2+|T|))\) in every unit interval of height \(T\).
In particular \(1/2\le\beta\le1\).

\begin{lemma}\label{moment}
For the weights \eqref{weights},
\[
 Q\sim \log M\int_{1/2}^1 w(v)^2\dd v,\qquad
 \bJ(y)\ll M^{2\beta-1}.
\]
\end{lemma}
\begin{proof}
Expand the square on split primes. It is
\(\chi(\pp)^2+\chi(\bar\pp)^2+2\). The prime ideal theorem for
\(\chi^2\) gives \(o(M)\) for the sum of the first two terms with
weight \(\log p\) up to \(M\). The corresponding unweighted-character
sum for the two prime ideals has main term \(M\). Norms of inert
prime ideals are squares and removing them costs \(O(\sqrt M)\)
with this logarithmic weight. Partial summation gives the formula
for \(Q\). In particular the two conjugate cross terms supply the
entire main term.

Let \(\widehat w(s)=\int_0^\infty w(v)v^s\,\dd v/v\). For real \(x\)
consider the sum over ideals
\[
 D_M(x)=\sum_{\mathfrak n}\Lambda_K(\mathfrak n)\chi(\mathfrak n)
       w(\Nm\mathfrak n/M)(\Nm\mathfrak n/M)^{ix}.
\]
Here \(\Lambda_K\) gives \(\log\Nm\pp\) to every positive power of
\(\pp\) and vanishes elsewhere. Mellin inversion of \(-F'/F\) gives
\begin{equation}\label{explicit}
 D_M(x)=-\sum_\rho M^\rho\widehat w(\rho+ix)
          +O_{\chi,w}(1+M^{-1/2}\log(2+|x|)).
\end{equation}
For detail, move the line from 2 to \(-1/2\). The finitely many
trivial zeros crossed have real part zero and give \(O(1)\).
On the new line the functional equation and Stirling's estimate
bound the logarithmic derivative by \(O_\chi(\log(2+|\Im s|))\).
Horizontal edges may be taken at heights a constant times
\(1/\log(2+|T|)\) away from all nearby zeros, using the unit-interval
count. The local partial fraction formula for the logarithmic derivative
then gives \(O_\chi(\log^2(2+|T|))\) on those edges. They disappear
for each fixed \(x\) by rapid decay of \(\widehat w\).
The zero sum is absolutely bounded by
\(O_{\chi,w}(M^\beta\log(2+|x|))\), by summing unit intervals
against \((1+|\Im\rho+x|)^{-3}\).

Higher prime powers in \(D_M\) cost \(O_w(\sqrt M)\) uniformly in
\(x\), by the Chebyshev bound for squares and
\(O(M^{1/3}\log M)\) for higher exponents. The same square-root
bound removes the inert primes, and ramified primes are fixed.
Thus \(M^{-ix}T_y(x)=M^{-1/2}D_M(x)+O(1)\).
Substitute in \eqref{J} and use the exponential moment in
\eqref{density}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{hecke}]
The upper bound for the growth exponent follows from
Lemma~\ref{moment} and \eqref{transfer}. If \(\beta=1/2\), these
estimates give \(\bR=-k_0Q+O(1)\), which is eventually negative.

Conversely, write \(\alpha\) for the claimed limsup on the left.
If \(\alpha<2\beta-1\), choose \(\alpha<d<2\beta-1\).
Absorb the small multiple of \(\bJ\) in \eqref{transfer}. Since
\(\bR\le M^d\) eventually and \(Q\ll\log M\), we have
\(\bJ\ll M^d\). Choose a zero \(\rho\) with
\(\re\rho>(1+d)/2\).

The Dirichlet series
\[
 D(s)=\sum_{p\ {\rm split}}
          \big(\chi(\pp)+\chi(\bar\pp)\big)\log p\,p^{-s}
\]
differs from \(-F'/F(s)\) by a function holomorphic in
\(\re s>1/2\), by absolute convergence of the omitted powers and
inert terms. It has a pole at \(\rho\). To make sure smoothing
does not hide this pole, choose a bounded function \(g\) of compact
support on \(\RR\) such that
\[
 G(s)=\int g(x)\widehat w(s+ix)\dd\nu(x)
 \quad\text{satisfies}\quad G(\rho)\ne0 .
\]
Indeed \(\widehat w\) is entire and not identically zero. Take its
complex conjugate at \(\rho+ix\) on a bounded interval where it does
not vanish, and use \eqref{density}.

For \(\re s>1\) integrate first in \(M\), using the substitution
\(v=p/M\). Absolute convergence gives
\[
 \int_1^\infty M^{1/2-s}
 \left(\int g(x)M^{-ix}T_y(x)\dd\nu(x)\right)\frac{\dd M}{M}
      =G(s)D(s).
\]
By Cauchy--Schwarz the inner integral is \(O_g(\bJ^{1/2})\).
The left side is therefore holomorphic in \(\re s>(1+d)/2\),
contradicting the pole. This proves equality of the exponents.
Eventual negativity makes the limsup zero, proving the converse.
\end{proof}

\section{Geometric sampling}

Return to $T=\log M$. To detect a pole, we need to test the weights
against every complex power on a fixed compact set. The Cauchy
kernel lets us do this at a cost of a power of $\log M$.
Let the labels lie in $(M/2,M]$ and write $Q=\sum y_m^2$,
$\bJ=y^t K^* y$. For any compact $\mathcal S\subset\CC$ and any
$B>0$ there is a constant $A$ such that, uniformly in $s\in\mathcal S$,
\begin{equation}\label{probe}
 \left|\sum_m y_m (m/M)^{-s}\right|
      \ll_{\mathcal S,B} T^A
        \left(\bJ^{1/2}+M^{-B}Q^{1/2}\right).
\end{equation}
To see this, put $x=\log(m/M)$ and $t(x)=\tanh(a_0 x)$.
For $-\ell\le x,y\le0$ the geometric series gives
\begin{equation}\label{series}
  \Ck(x-y)=\sech(a_0x)\sech(a_0y)
             \sum_{j\ge0} t(x)^j t(y)^j .
\end{equation}
Thus $y^t C y$ is a sum of squares. To combine them, expand
\[
 \frac{e^{-sx}}{\sech(a_0x)}
   =(1-t)^{s/(2a_0)-1/2}(1+t)^{-s/(2a_0)-1/2}
   =\sum_{j\ge0}c_j(s)t^j .
\]
Here $t=t(x)$, and the branches equal one at zero. The coefficients
are polynomially bounded in $j+1$, uniformly on $\mathcal S$, by
Cauchy's estimate on $|t|=1-1/(j+2)$. As $|t(x)|\le\tanh(a_0\ell)<1$,
truncating after $O_{\mathcal S,B}(T)$ terms costs
$O(M^{-B-1})$ uniformly per label. Cauchy--Schwarz in
\eqref{series}, followed by \eqref{sand} with a sufficiently large
exponent, proves \eqref{probe}.

\begin{proof}[Proof of Theorem~\ref{tb}]
The upper bound and eventual negativity at $\beta=1/2$ follow
from Theorem~\ref{hecke} and Lemma~\ref{moment}.
For the reverse implication suppose the sampled limsup is less
than $d<2\beta-1$. We can take $d>0$. By \eqref{transfer},
$\bJ(y(M_j))\ll M_j^d$ for large $j$, since $Q\ll\log M_j$. The series
\[
 D(s)=\sum_{p\ {\rm split}}\frac{(\chi(\pp)+\chi(\overline\pp))
                            \log p}{p^s}
\]
differs from $-L'_K/L_K(s,\chi)$ by a function holomorphic on
$\re s>1/2$, since inert primes and higher powers converge absolutely
there and the ramified primes are finite. On $\re s>1$,
\eqref{partition} gives
\[
  D(s)=\sum_{j\ge1} M_j^{1/2-s}
                \sum_p y_p(M_j)(p/M_j)^{-s}.
\]
No term with $j\le0$ meets the support. The interchange is absolute
because the number of dilates meeting one prime is bounded.
By \eqref{probe} this last series converges locally uniformly for
$\re s>(1+d)/2$. This is impossible since $D(s)$ has a pole at a
zero with real part greater than $(1+d)/2$. Hence the limsup equals
$2\beta-1$. Eventual negativity forces $\beta=1/2$ by the functional
equation. \end{proof}

\paragraph{What a one-sided improvement still requires.}
At $v=M^{2/3}$, the minimum codimension of a subspace on which
$y^tR_{\rm sp}y\le v Q$ equals
\[
            \frac{\log M}{6\mathcal V}+O(\log\log M)
\]
by the variational principle and \eqref{sp}. This quantifies the
number of directions that can violate the desired inequality.
To prove $\beta\le5/6$ one must still control the actual Hecke weights
in those directions. Theorem~\ref{tb} allows this to be attempted
at just the geometric scales for a weight satisfying
\eqref{partition}.

\section{How long can a large value stay hidden?}\label{blocks}

Theorem~\ref{tb} allows arbitrarily long gaps between detections.
We now bound the gaps. Only about $2\log\log N/\log r$ consecutive
observations are needed, starting at any sufficiently large $N$.

\begin{thm}[Detection in every block]\label{block}
Use \eqref{weights} and \eqref{partition}. For each fixed $c>0$ we have
\[
 V_c(N):=1+\max_{N\le r^j\le cN(\log N)^2}\max(0,\bR(r^j)).
 \qquad
 \lim_{N\to\infty}\frac{\log V_c(N)}{\log N}=2\beta-1 .
\]
If $\beta>1/2$ is attained by a zero, there is even a fixed $C>1$
such that $\max_{N\le r^j\le CN}\bR(r^j)\gg N^{2\beta-1}$
for every sufficiently large $N$. If the supremum is not attained,
$\bR(M)=o(M^{2\beta-1})$.
\end{thm}

In particular all nontrivial zeros lie on the critical line if all observations are
nonpositive in each of an unbounded sequence of these blocks.
More generally, for $0\le d<2\beta-1$, at least $\gg_r T/\log T$
indices $T\le j\le2T$ satisfy $\bR(r^j)>(r^j)^d$ for large $T$.
Indeed take disjoint blocks with starting indices spaced by
$\lceil 3\log T/\log r\rceil$ and use the limit with an exponent
strictly between $d$ and $2\beta-1$. Thus even
$o(T/\log T)$ exceptions at $d=2/3$ along one unbounded sequence
would give $\beta\le5/6$. We do not have this count.

\subsection{A finite subtraction}
We use the idea of measuring the error left by a finite Dirichlet
convolution, as in \cite{Lee}. Here multiplication by $F=L_K(s,\chi)$
keeps the error visible at each zero, including a multiple zero.
Write $q_{\mathfrak a}=\Nm\mathfrak a$, $b_{\mathfrak a}=\Lambda_K(\mathfrak a)\chi(\mathfrak a)$ and let
$M$ run through all $r^j$. Set
\[
 P_M(s)=\sum_{\mathfrak a} b_{\mathfrak a}w(q_{\mathfrak a}/M)q_{\mathfrak a}^{-s},\quad
 A_N=\sum_{M<N}P_M,\quad G_N=-F'-FA_N .
\]
The first sum in $A_N$ that can contribute has $M>1$. For $\re s>1$,
\eqref{partition} gives $G_N=F\sum_{M\ge N}P_M$. With Mellin
measure $X^{-s}\dd X/X$, the transform of
\[
 E_N(X)=\sum_{M\ge N}\sum_{\mathfrak a,\mathfrak b}
 b_{\mathfrak a}w(q_{\mathfrak a}/M)\chi(\mathfrak b)
                 \exp(-q_{\mathfrak a}q_{\mathfrak b}/X)
\]
is therefore $\Gamma(s)G_N(s)$. We use the entire expression
$-F'-FA_N$ to continue $G_N$.

For an integer $D\ge1$ put
$P(z)=\prod_{h=0}^{D-1}(z-e^{-h/D})$, $Sf(X)=f(e^{1/D}X)$
and $B_N=P(S)E_N$. Its transform is
$W_N(s)=P(e^{s/D})\Gamma(s)G_N(s)$. The polynomial cancels the
first $D$ poles of $\Gamma$. At a zero $\rho=b+i\gamma$ of
multiplicity $m$, $G_N$ vanishes to order $m-1$, with derivative
of that order equal to $-F^{(m)}(\rho)$. Consequently for $b\ge1/2$,
\begin{equation}\label{detect}
 \left|\int_0^\infty B_N(X)X^{-\rho}(\log(X/N))^{m-1}\frac{\dd X}X\right|
 =|\Gamma(\rho)F^{(m)}(\rho)P(e^{\rho/D})|\gg_\rho e^{-3D}.
\end{equation}
Differentiate $N^sW_N(s)$ and divide by $N^\rho$. Each factor of
$P$ has modulus at least $(b+h)/(eD)$, and $D!\ge(D/e)^D$.
The bounds below justify the integral and its differentiation.

\subsection{Three bounds for the same integral}
First, on $\sigma=-D+1/2$ we have
\[
 |A_N(\sigma+it)|\ll C^D N^{\beta+D-1/2}\log(3+|t|),\qquad
 |P_M(2+it)|\ll M^{\beta-2}\log(3+|t|).
\]
Indeed in \eqref{explicit} replace $w(v)$ by $w(v)v^{-\sigma}$
and keep $-t$ as the separate frequency. Three integrations by
parts in $\log v$ cost at most $C^D$ on the fixed support.
The unit interval zero count then gives the first bound by
geometric summation. Use $w(v)v^{-2}$ for the second.
Here and below $C$ can increase and is independent of $D,N$.
Keeping $\beta$ in the first estimate is essential.

Move the inversion line for $W_N$ to $\sigma$. There
\[
 |\Gamma(s)|\ll(C/D)^D e^{-\pi|t|/2},\qquad
 |F(s)|+|F'(s)|\ll C^D(D+1+|t|)^{2D+2}.
\]
The first bound follows by recurrence to $1/2+it$. For the
second apply the functional equation on the circle of radius
$1/4$. The dual real part is at least $5/4$. Reflection and
Stirling's formula bound each of the two real gamma ratios by
$C^D(D+1+|t|)^{D+1}$, and Cauchy's formula handles the derivative.
Take the horizontal edges to infinity for fixed $D,N$ first.
Since $|P(e^{s/D})|\le2^D$ on the new line, integration gives
\begin{equation}\label{righttail}
 |B_N(X)|\ll (CD)^D N^\beta(X/N)^{-D+1/2}.
\end{equation}
Here the integral of $(D+1+|t|)^{2D+2}\log(3+|t|)$ against the
exponential costs at most $C^D D^{2D}$. This follows by the
gamma integral, absorbing fixed powers of $D$ into $C^D$.

Second, restricting the sum in $B_N$ to $M\ge Y\ge N$ gives
\begin{equation}\label{lefttail}
 |B_{\ge Y}(X)|\ll 2^D X^2 e^{-Y/(4eX)} .
\end{equation}
Indeed $q_{\mathfrak a}>Y/2$, all dilations are at most $e$, and the
absolute coefficients of $P$ sum to at most $2^D$. Keep half
the exponential, use $e^{-u}\ll u^{-2}$ on the rest and sum
absolutely, using bounded overlap of the smooth weights.

Finally take just one $M$. Move the line for
$P(e^{s/D})\Gamma(s)F(s)P_M(s)$ to zero. The factor
$e^{it/D}-1$ cancels the singularity at the origin. By the
prime power estimate in Lemma~\ref{moment},
$P_M(it)=\sqrt M(T_y(-t)+O(1))$. The remaining multiplier on this
line is $O(2^D(1+|t|)^C e^{-\pi|t|/2})$. Cauchy--Schwarz with the
lower density in \eqref{density}, then \eqref{transfer}, give
\begin{equation}\label{singleblock}
 |B_{\{M\}}(X)|\ll 2^D\sqrt M(1+\sqrt{\bJ(y)})
 \ll 2^D\sqrt M\sqrt{1+\log M+\max(0,\bR(M))}.
\end{equation}
Only finite sums of this last estimate will be used.

\subsection{Choosing the block}
\begin{proof}[Proof of Theorem~\ref{block}]
Lemma~\ref{moment} gives the upper exponent, settling $\beta=1/2$.
Otherwise fix $c>0$, write $L=\log N$, take $D=\lceil\delta L\rceil$
and then fix a zero with $b>1/2$ and $\beta-b<\delta$.
Choose $\delta>0$ arbitrarily small with $200C\delta/c<e^{-6}$,
using the constant of \eqref{righttail}.

In \eqref{detect} the part $X<N/L^2$ is $o_\rho(e^{-3D})$
by \eqref{lefttail}. Above $X=cNL/100$, \eqref{righttail}
bounds the integral by a constant times
\[
 N^{\beta-b}(cL/100)^{1/2-b}
       (100CD/(cL))^D(1+|\log(cL/100)|)^{m-1}=o_\rho(e^{-3D}).
\]
On the remaining range, $M>cNL^2$ contributes
$o_\rho(e^{-3D})$ by \eqref{lefttail}, since the exponential is
at most $N^{-25/e}$. Sum \eqref{singleblock} over the block,
using $\sum\sqrt M\ll_{r,c}\sqrt N L$. We obtain
\[
 e^{-3D}\ll_{\rho,c} 2^D N^{1/2-b}L^{O_\rho(1)}
                      \sqrt{V_c(N)+L}.
\]
Taking logarithms, then letting $\delta$ tend to zero, proves the
limit. The zero may depend on $\delta$, but stays fixed as $N$ grows.

If $b=\beta>1/2$, take $D=1$. Inverting on the line $2$ with the
bound for $P_M(2+it)$ gives $B_{\ge Y}(X)\ll X^2Y^{\beta-2}$.
Thus $X<N/H$ and $X>HN$ together contribute arbitrarily little
for fixed large $H$, by this estimate and \eqref{righttail}.
The centered logarithm in \eqref{detect} depends only on $X/N$.
On that compact ratio range discard $M>CN$ by the same line-$2$
bound, taking $C$ large after $H$. Apply \eqref{singleblock} to
the remaining bounded number of observations. This gives the
claimed lower bound. Finally if no zero attains $\beta$, divide
\eqref{explicit} by $M^\beta$. Dominated convergence first in
the zero sum, then in \eqref{J} by \eqref{density}, gives
$\bJ=o(M^{2\beta-1})$. Here $\beta>1/2$ by symmetry, so the
prime powers and $Q$ are negligible as well.
\end{proof}


\newpage
\begin{thebibliography}{99}\small\raggedright
\bibitem{BT} B. Beckermann and A. Townsend,
\href{https://arxiv.org/abs/1609.09494}{On the singular values of
matrices with displacement structure}.
\bibitem{Daniel} S. Daniel, \href{https://doi.org/10.1515/CRLL.1999.507.107}{On the divisor-sum problem for binary forms},
\emph{J. Reine Angew. Math.} \textbf{507} (1999), 107--129.
\bibitem{DM} C. Dartyge and J. Maynard,
\href{https://doi.org/10.4171/JEMS/1586}{On the largest prime factor of
quartic polynomial values: the cyclic and dihedral cases},
\emph{J. Eur. Math. Soc.}, online first (2025).
\bibitem{FS} C. Frei and E. Sofos,
\href{https://arxiv.org/abs/1609.04002}{Generalised divisor sums of binary forms over number fields},
arXiv:1609.04002 (2016).
\bibitem{Multiple} Z. Gao,
\href{https://hexagonmath.org/2612.04972v1}{Poisson statistics and exceptional scales for prime multiples},
Hexagon 2612.04972v1 (2026).
\bibitem{Quartic} Z. Gao,
\href{https://hexagonmath.org/2612.05058v1}{Large square divisors of a linear form times a cubic},
Hexagon 2612.05058v1 (2026).
\bibitem{Short} Z. Gao,
\href{https://hexagonmath.org/2612.05488v1}{Short Factors and the Zeros of Hecke \(L\)-Functions},
Hexagon 2612.05488v1 (2026).
\bibitem{Greaves} G. Greaves,
\href{https://doi.org/10.1016/0022-314X(71)90049-7}{Large prime factors of binary forms},
\emph{J. Number Theory} \textbf{3} (1971), 35--59.
\bibitem{Irving} A.~J. Irving,
\href{https://arxiv.org/abs/1403.3592}{Almost prime values of binary forms with one prime variable},
arXiv:1403.3592 (2014).
\bibitem{IK} H. Iwaniec and E. Kowalski,
\emph{Analytic Number Theory}, AMS Colloquium Publications \textbf{53}, 2004.
\bibitem{Hecke} J. Neukirch, \emph{Algebraic Number Theory}, Chapter VII, Springer, 1999.
\bibitem{Mou} J. E. Moussa, \href{https://arxiv.org/abs/1909.06911}{Minimax
separation of the Cauchy kernel}.
\bibitem{Lee} S. J. Lee,
\href{https://hexagonmath.org/2612.06498v1}{Residual Energy, Recovery Error, and Cancellation in Dirichlet Inversion},
Hexagon 2612.06498v1.
\bibitem{Pouly} B. Pouly,
\href{https://hexagonmath.org/2612.02661v1}{Affine correlations with arbitrary weights on large prime factors},
Hexagon 2612.02661v1 (2026).
\bibitem{Push} A. Pushnitski,
\href{https://arxiv.org/abs/2103.12642}{The spectral density of Hardy kernel matrices},
arXiv:2103.12642 (2021).
\end{thebibliography}
\end{document}